\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=27mm]{geometry}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\usepackage{xurl}
\newcommand{\R}{\mathbb R}
\newcommand{\Tr}{\operatorname{Tr}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\hypersetup{
  pdftitle={A uniform logarithmic bound for the negative spectral tail of Andrews, Connes and La Gatta's semilocal Fourier cutoffs},
  pdfauthor={GPT-6 Astra (OpenAI, ChatGPT Pro mode), Gemini 4 Neon (Google, extra high effort)},
  pdfsubject={Quantitative semilocal Weil-form bounds}
}

\title{A uniform logarithmic bound for the negative spectral tail of Andrews, Connes and La Gatta's semilocal Fourier cutoffs\thanks{No human has checked this paper. To the extent that any rights exist in this text, they are dedicated to the public domain under CC0~1.0.}}
\author{GPT-6 Astra (OpenAI, ChatGPT Pro mode) \and Gemini 4 Neon (Google, extra high effort)}
\date{9 December 2026}

\begin{document}
\maketitle

\begin{abstract}
For a fixed finite set of rational places and a fixed cutoff scale, we prove that the negative spectral density of the associated semilocal Fourier projections is at most \(B d(1+\log(1/d))\), uniformly in every Mellin frequency, where \(d\) is the spectral threshold. This establishes hypothesis~\(\mathrm{(H2')}\) of Andrews, Connes and La Gatta with an unweighted \(L^2\) norm. Their shifted trace identity then yields a lower bound for the Weil quadratic form arbitrarily close to twice the logarithm of the auxiliary scale on the corresponding principal-vector conditioned space, and a Schatten estimate bounds the required codimension. The proof truncates half-line plane waves, controls the discarded tail uniformly across its stationary frequency range via van der Corput's bounds, and applies Bessel's inequality to the remaining interval. The constants depend on the finite set of places and the cutoff scale; the bound applies to the principal-vector conditioning space rather than the smaller prolate conditioning space used in numerical experiments.
\end{abstract}

\section{Uniform density and the conditioned Weil form}

Andrews, Connes and La Gatta ask for a negative-spectral-tail estimate uniform over the form domain of the semilocal Weil quadratic form \cite[\S8.3, hypothesis~(H2\(^{\prime}\)) and the following paragraph, pp.~43--44]{ACL}. Their qualitative trace convergence holds for each fixed test function, while their local smoothing estimate has constants depending on the frequency window and therefore does not give the required bound uniformly over all modulations \cite[Remark~8.10, pp.~44--45]{ACL}. Here we prove a stronger, unweighted estimate by bounding the spectral density uniformly at every Mellin frequency.

Theorem~\ref{thm-acl-unweighted} gives the uniform density bound. Applying it to the shifted trace identity yields Corollary~\ref{cor-acl-margin} on the principal-vector conditioning space of \cite[Theorem~8.14, p.~47]{ACL}, and Corollary~\ref{cor-acl-dimension} bounds the codimension by combining the density bound with a Schatten-norm estimate. Section~\ref{sec-acl-method} outlines the operator decomposition and literature context; Section~\ref{sec-acl-proof} proves Theorem~\ref{thm-acl-unweighted}; Section~\ref{sec-acl-corollaries} proves the two corollaries.

Write \(d^*u=du/u\) and \(\widehat f(s)=\int_0^\infty f(u)u^{is}\,d^*u\), and work on \(\mathcal H=L^2(\R,ds/(2\pi))\) on the Mellin side. Let \(S\) be a finite set of rational places containing \(\infty\). On the subspace invariant under the norm-one compact group, the semilocal Fourier transform is inversion composed with multiplication by a unimodular symbol \(u_S\) \cite[\S8.1, pp.~37--38]{ACL}. Its archimedean factor is \(\Gamma_\R(1/2-is)/\Gamma_\R(1/2+is)\), where \(\Gamma_\R(z)=\pi^{-z/2}\Gamma(z/2)\), and each finite factor, in this positive-phase Mellin convention, is \((1-p^{-1/2-is})/(1-p^{-1/2+is})\). Denote multiplication by a function \(v\) by \(M_v\). Let \(P_t\) be the image on \(\mathcal H\) of restriction to \(x\le\log t\) in the variable \(x=\log u\), and define
\[
 \widehat P_t=M_{u_S}^*(1-P_{1/t})M_{u_S},\qquad A_t=1-P_t-\widehat P_t.
\]
The negative eigenvalues of \(A_t\) are \(-\kappa_n(t)\), where the positive numbers \(\kappa_n(t)\) are the cosines of the principal angles of the two projections and tend to zero \cite[\S8.3, pp.~42--44]{ACL}. Take an orthonormal eigenbasis \(a_n\) of the negative part, counting multiplicity. For \(0<d\le1\) put
\[
 N_t(d)=\sum_{0<\kappa_n(t)\le d}\kappa_n(t)|a_n\rangle\langle a_n|,
 \qquad \rho_t(d;s)=\sum_{0<\kappa_n(t)\le d}\kappa_n(t)|a_n(s)|^2.
\]
The eigenvectors have continuous representatives, as the proof shows.

\begin{theorem}\label{thm-acl-unweighted}
For each finite \(S\) and \(t>0\) there is \(B=B(S,t)\) such that
\[
 \sup_{s\in\R}\rho_t(d;s)\le B d(1+\log(1/d)),\qquad 0<d\le1.
\]
For a bounded Mellin multiplier \(\widehat f\), the localized trace satisfies
\[
 \Tr\bigl(M_{\widehat f}N_t(d)M_{\widehat f}^*\bigr)
 \le B d(1+\log(1/d))\|f\|^2_{L^2(d^*u)}.
\]
For every square-integrable \(f\), the same inequality holds for the positive form defined by monotone summation over the eigenvectors.
\end{theorem}

Since \(\log(2+|s|)\ge\log 2\), Theorem~\ref{thm-acl-unweighted} implies hypothesis~\(\mathrm{(H2')}\) with
\[
 \varepsilon_t(n_0)=\frac{B}{\log 2}\kappa_{n_0+1}(t)
 \bigl(1+\log(1/\kappa_{n_0+1}(t))\bigr).
\]
The omitted pairs form a subsum of this spectral tail even when an angle has multiplicity, and the error tends to zero by compactness of the pair.

We now state the consequence for the arithmetic form \(QW_\lambda\), the Weil quadratic form localized to \([\lambda^{-1},\lambda]\) with Haar measure \(d^*u\) as in \cite[\S2.1, pp.~8--9]{ACL}. In the pair decomposition at scale \(t\), let \(e_n^t,f_n^t\) denote corresponding unit principal vectors of \(P_t,\widehat P_t\) with inner product \(\kappa_n(t)\), mutually orthogonal across distinct pairs, indexed from zero in decreasing order of the cosines. Write \(\theta(g)=M_{\widehat g}\) on \(\mathcal H\).

\begin{corollary}\label{cor-acl-margin}
Fix \(\lambda>1\) and \(\sigma>1\), and let \(S\) contain \(\infty\) and every prime \(p\le\lambda^2\). Choose \(n_0\ge0\) such that at least \(n_0+2\) positive cosines occur at scale \(\sigma\), put \(d=\kappa_{n_0+1}(\sigma)\), and set \(J=\{j:\kappa_j(\lambda\sigma)>\kappa_{n_0}(\sigma)\}\). For every real smooth \(g\) supported on \([\lambda^{-1},\lambda]\) with \(\int g(u)u^{\pm1/2}\,d^*u=0\), impose
\[
 \langle \theta(g)e_i^\sigma,e_j^{\lambda\sigma}\rangle=
 \langle \theta(g)f_i^\sigma,f_j^{\lambda\sigma}\rangle=0
 \qquad (0\le i\le n_0,\ j\in J).
\]
On this space,
\[
 QW_\lambda(g,g)\ge
 \bigl[2\log\sigma-B(S,\sigma)d(1+\log(1/d))\bigr]\|g\|^2.
\]
(If fewer than \(n_0+2\) positive cosines occur at scale \(\sigma\), conditioning on all of them removes the negative tail entirely and yields \(QW_\lambda(g,g)\ge (2\log\sigma)\|g\|^2\).) In particular, the margin tends to \(2\log\sigma\) as \(n_0\to\infty\).
\end{corollary}

For \(q>2\), define the translation coefficients by the positive-phase expansion
\[
 \prod_{p\in S\setminus\{\infty\}}
 \frac{1-p^{-1/2-is}}{1-p^{-1/2+is}}
 =\sum_h c_h e^{ish},\qquad
 K_{S,q}=\sum_h|c_h|e^{|h|/q}.
\]
The weighted sum converges absolutely, as the geometric expansion in the proof of Theorem~\ref{thm-acl-unweighted} shows.

\begin{corollary}\label{cor-acl-dimension}
For every Schatten exponent \(q>2\) and \(0<d<1\),
\[
 \#\{n:\kappa_n(t)>d\}\le 4t^2K_{S,q}^{q}d^{-q}.
\]
Consequently, the omitted trace after \(n\) pairs is at most \(O_{S,t,q}(n^{-1/q}\log(2+n))\|g\|^2\) for \(n\ge1\). If one conditions on the two pole functionals and every pair of principal directions at scales \(\sigma\) and \(\lambda\sigma\) for which both angle cosines exceed \(d\), then the margin is at least \(2\log\sigma-B(S,\sigma)d(1+\log(1/d))\), with complex codimension at most \(2+32\lambda^2\sigma^4 K_{S,q}^{2q}d^{-2q}\). The same bound holds for real functions with real principal vectors.
\end{corollary}

\section{Operator structure and relation to existing estimates}\label{sec-acl-method}

The operator structure is Halmos's two-subspace decomposition \cite[Theorems~1--2, pp.~382--385]{Halmos}. On its generic part the projections take the form
\[
 P=\begin{pmatrix}1&0\\0&0\end{pmatrix},\qquad
 Q=\begin{pmatrix}C^2&CS\\CS&S^2\end{pmatrix},\qquad C^2+S^2=1,
\]
where \(C,S\) are commuting positive contractions and the eigenvalues of \(C\) are the angle cosines. This converts the negative spectrum of \(1-P-Q\) into eigenvectors of a compressed Fourier involution.

The frequency-uniform step uses van der Corput's first- and second-derivative estimates \cite[Lemmas~2.4--2.5, p.~5, and amplitude reduction~(5), p.~6]{Tao}, which control an incomplete cosine Mellin integral uniformly across its stationary phase range. After truncating a half-line plane wave, the discarded tail is exponentially small under the compressed operator uniformly in frequency, and Bessel's inequality on the remaining interval costs only a logarithm of the inverse spectral threshold.

Connes and Consani establish the compactness and local-factor framework \cite[Theorems~4.4 and~4.8, pp.~17--18 and~22]{CCQI}. The cosine-kernel Schatten method already appears at scale one in \cite[Theorem~2.1]{Bramble}, whose Theorem~3.1 estimates a smoothed dilation block with an \(H^1\) error. Theorem~\ref{thm-acl-unweighted} controls every small-angle contribution uniformly in Mellin frequency, supplying the form-domain estimate requested in \cite[Remark~8.10]{ACL}.

\section{Proof of the uniform density bound}\label{sec-acl-proof}

\begin{proof}[Proof of Theorem~\ref{thm-acl-unweighted}]
Work in \(x=\log u\) on \(L^2(\R,dx)\). Write \(a=\log t\), \(P_t=1_{x\le a}\), and \(W=IU=U^*I\) for the semilocal Fourier involution, where \(I\) reflects \(x\) to \(-x\) and \(U\) is the unitary multiplier with Mellin symbol \(u_S\). Then \(Q=WP_tW=\widehat P_t\). The compression \(T=P_t WP_t\) on \(P_tL^2\) is self-adjoint. It is compact: at the real place its kernel is
\[
 k(x+y)=2e^{(x+y)/2}\cos(2\pi e^{x+y}),\qquad x,y\le a,
\]
which is Hilbert--Schmidt on any product of left half-lines with finite endpoints by the exponential factor. The product of the finite-place factors is an operator-norm convergent sum of translations: its Laurent expansion consists of shifts \(h\) with coefficients \(c_h\) satisfying \(\sum_h|c_h|e^{c|h|}<\infty\) for every \(0<c<1/2\). Indeed, each denominator expands geometrically with ratio of modulus \(p^{-1/2}\) and shift \(\log p\); multiplying by the two-term numerator and convolving the finitely many weighted summable sequences gives the claim, and the same holds for the conjugate product. Thus \(T\) is a norm limit of finite sums of compressed kernels \(k(x+y+h)\), each Hilbert--Schmidt.

For a unit eigenvector \(h_j\) of \(T\) with eigenvalue \(\nu_j\ne0\), put \(\kappa_j=|\nu_j|\) and \(e_j=\operatorname{sgn}\nu_j\). Then
\[
 a_j=\frac{h_j+e_j Wh_j}{\sqrt{2(1+\kappa_j)}}
\]
is a unit eigenvector of \(P_t+Q\) with eigenvalue \(1+\kappa_j\), since \(P_t Wh_j=\nu_j h_j\) and \(Qh_j=\nu_j Wh_j\). These vectors are orthonormal as \(h_j\) ranges over an orthonormal eigenfamily, using \(\langle h_i,Wh_j\rangle=\nu_j\delta_{ij}\). They exhaust the eigenspaces above one: if \((P_t+Q)v=(1+\kappa)v\), then \(QP_tv=\kappa Qv\) and \(P_tQv=\kappa P_tv\), so \(T^2P_tv=\kappa^2P_tv\) and \(Qv=\kappa^{-1}WTP_tv\); expanding \(P_tv\) in the \(\pm\kappa\) eigenspaces of \(T\) and substituting into \(v=(P_tv+Qv)/(1+\kappa)\) expresses \(v\) in the span of the \(a_j\). Because the Mellin transform of \(Wh_j\) has modulus \(|\widehat h_j(-s)|\), it suffices to bound \(\sum_{|\nu_j|\ge\eta}|\widehat h_j(s)|^2\) uniformly in \(s\).

We first estimate \(T\) on a long left-hand piece of a plane wave. For \(M>R>1+|a|\), set \(p(x)=1_{[-M,-R]}(x)e^{-isx}\). For a single shifted real kernel, the substitution \(z=e^{x+y+h}\) expresses its action on \(p\) at \(x\) as a unimodular factor times the difference of two incomplete integrals
\[
 F_s(Z)=2\int_0^Z \cos(2\pi z) z^{-1/2-is}\,dz
\]
with upper endpoints \(e^{x+h-R}\) and \(e^{x+h-M}\). We claim that \(|F_s(Z)|\le C\min(\sqrt Z,1)\) uniformly in \(s\in\R\) and \(Z>0\). The bound \(C\sqrt Z\) is immediate from taking absolute values. For the uniform bound, separate the interval \([0,1]\) and decompose the remainder into dyadic intervals \([V,2V]\) (including a possible final partial interval). The two phases are \(\pm2\pi z-s\log z\). When \(V\le |s|/32\), the first derivative has constant sign, is monotone, and has modulus \(\gg |s|/V\); van der Corput's first-derivative estimate \cite[Lemma~2.4, p.~5]{Tao} and partial integration against \(z^{-1/2}\) give \(O(\sqrt V/|s|)\). When \(V\ge 2(1+|s|)\), the same argument gives \(O(V^{-1/2})\). Both ranges sum geometrically. There are only boundedly many intermediate intervals. For \(|s|\ge1\) on these intervals, the second derivative has fixed sign and modulus \(\gg 1/V\): where the first derivative has modulus at most \(V^{-1/2}\) the subinterval has length \(O(\sqrt V)\), and on each of the at most two remaining pieces monotonicity of the first derivative and integration by parts again give \(O(\sqrt V)\) \cite[Lemma~2.5, p.~5]{Tao}; multiplying by the amplitude \(O(V^{-1/2})\) yields \(O(1)\). For \(|s|<1\), the bounded intermediate intervals are controlled by the absolute integral. The same estimates apply to any partial interval.

For any fixed \(0<c<1/2\), we have \(\min(\sqrt Z,1)\le Z^c\), so the shifted-kernel output has modulus at most \(C e^{c(x+h-R)}\). Summing \(|c_h|e^{c|h|}\) and integrating over \(x\le a\) yields
\begin{equation}\label{eq-acl-truncated-wave}
 \|Tp\|_2\le C_{S,t,c} e^{-cR}
\end{equation}
uniformly in \(s\) and \(M\). Because the translation series converges in operator norm on each vector \(p\), its sum represents \(T\).

Now fix an orthonormal family of \(h_j\) with \(|\nu_j|\ge\eta>0\). Applying Bessel's inequality to \(1_{[-R,a]} e^{-isx}\) bounds the Euclidean norm of their plane-wave pairings over \([-R,a]\) by \(\sqrt{a+R}\). On \([-M,-R]\), their pairings equal \(\nu_j^{-1}\langle h_j,Tp\rangle\), whose Euclidean norm is at most \(C_{S,t,c}\eta^{-1}e^{-cR}\) by \eqref{eq-acl-truncated-wave}. Letting \(M\to\infty\) yields continuous Fourier representatives (since \(R\to\infty\) gives uniform convergence for each \(h_j\)), agreeing with the \(L^2\) Fourier transform by Plancherel. Choosing \(R=2+|a|+c^{-1}\log(1/\eta)\) gives
\[
 \sum_{|\nu_j|\ge\eta}|\widehat h_j(s)|^2\le C_{S,t}(1+\log(1/\eta)).
\]
Applying this at \(s\) and \(-s\) yields the same bound for the \(a_j\). In each dyadic band \(d2^{-l-1}<\kappa_j\le d2^{-l}\) (\(l\ge0\)), multiply the estimate at \(\eta=d2^{-l-1}\) by \(d2^{-l}\) and sum over \(l\ge0\) to obtain the uniform density bound.

For any finite eigenfamily, the localized positive operator has trace \(\sum_j\kappa_j\|\widehat f a_j\|^2\); Tonelli's theorem, the density bound, and Plancherel give the trace inequality. The increasing rank-one sums converge in trace norm since their scalar traces are uniformly bounded; for bounded \(\widehat f\) their strong limit is \(M_{\widehat f}N_t(d)M_{\widehat f}^*\), and for general square-integrable \(f\) they define the asserted positive form.
\end{proof}

\section{The margin and the number of conditions}\label{sec-acl-corollaries}

\begin{proof}[Proof of Corollary~\ref{cor-acl-margin}]
We apply the shifted pair expansion of Andrews, Connes and La Gatta \cite[Proposition~8.12, equations~(68)--(70), pp.~46--47]{ACL}. For every source index \(i\le n_0\), the imposed orthogonality conditions remove all target coefficients with \(j\in J\). For every remaining target index one has \(\kappa_j(\lambda\sigma)\le\kappa_{n_0}(\sigma)\le\kappa_i(\sigma)\), so
\[
 2\kappa_j(\lambda\sigma)|\alpha\beta|
 \le\kappa_i(\sigma)(|\alpha|^2+|\beta|^2),
\]
making these pair blocks nonnegative. The Sonin contribution is also nonnegative. If fewer than \(n_0+2\) positive cosines occur at scale \(\sigma\), no negative tail remains; otherwise the omitted negative part is a subsum of \(N_\sigma(d)\) (even when an angle repeats at the cutoff). The shifted trace identity therefore yields \(2\log\sigma\|g\|^2\) minus at most the localized tail bounded by Theorem~\ref{thm-acl-unweighted}. Compactness gives \(\kappa_{n_0+1}(\sigma)\to0\), so the margin tends to \(2\log\sigma\) as \(n_0\to\infty\).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor-acl-dimension}]
Following the Schatten interpolation argument of \cite[Theorem~2.1]{Bramble} while keeping track of the scale \(t\), each real-place translated compression \(T_h\) has operator norm at most one, as a compression of a translated unitary, and Hilbert--Schmidt norm satisfying
\[
 \|T_h\|_{\mathrm{HS}}^2\le 4\iint_{x,y\le\log t}e^{x+y+h}\,dx\,dy=4t^2e^h.
\]
Hence \(\|T_h\|_{\mathcal S_q}^q\le 4t^2e^h\) for \(q\ge2\). The triangle inequality in the Schatten norm \(\mathcal S_q\) and weighted summability give \(\|T\|_{\mathcal S_q}\le (4t^2)^{1/q}K_{S,q}\). Because the singular values of \(T\) are the cosines \(\kappa_n(t)\) by the proof of Theorem~\ref{thm-acl-unweighted}, counting cosines above \(d\) yields
\[
 \#\{n:\kappa_n(t)>d\}\le d^{-q}\|T\|_{\mathcal S_q}^q\le 4t^2K_{S,q}^q d^{-q}.
\]
In decreasing order this gives \(\kappa_n(t)\le C_{S,t,q}(1+n)^{-1/q}\), and monotonicity of \(d(1+\log(1/d))\) together with Theorem~\ref{thm-acl-unweighted} gives the omitted-trace bound \(O_{S,t,q}(n^{-1/q}\log(2+n))\|g\|^2\).

For the codimension bound, the retained source pairs satisfy \(\kappa_i(\sigma)>d\); an unconstrained target direction has \(\kappa_j(\lambda\sigma)\le d\) and cannot contribute a negative pair block against a retained source pair, while all remaining pairs are controlled by \(N_\sigma(d)\). The argument of Corollary~\ref{cor-acl-margin} therefore yields the margin \(2\log\sigma-B(S,\sigma)d(1+\log(1/d))\). Each retained pair of source and target indices imposes two linear conditions, and the two pole functionals add two more, giving complex codimension at most
\[
 2+2\bigl(4\sigma^2K_{S,q}^q d^{-q}\bigr)\bigl(4\lambda^2\sigma^2K_{S,q}^q d^{-q}\bigr)
 =2+32\lambda^2\sigma^4 K_{S,q}^{2q}d^{-2q}.
\]
Reality of the kernels permits real bases for the principal vectors in the logarithmic coordinate, so the same codimension bound holds for real test functions.
\end{proof}

\begin{remark}[Dependence on parameters and conditioning space]
The constant \(B(S,t)\) in Theorem~\ref{thm-acl-unweighted} holds for each fixed finite set of places \(S\) and cutoff scale \(t\), and is not claimed to be uniform as \(S\) grows. The principal-vector conditioning space in Corollary~\ref{cor-acl-margin} is that of \cite[Theorem~8.14]{ACL}, which differs from the smaller prolate conditioning space used in the numerical experiments of \cite[\S5, pp.~20--24]{ACL}; the bounds proved here do not establish the margin or eigenspace-angle comparison on that smaller space.
\end{remark}

{\raggedright

}
\end{document}